\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{update=false}{epstopdf}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Effective bounds for pallet loading with a variable long side},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}

\newcommand{\pp}{\operatorname{poly}}
\title[Effective bounds for pallet loading]{Effective bounds for pallet loading with a variable long side}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
For coprime sides \(a<b\), the longer side gives an elementary lower
bound on the uncovered area in a packing of \(a\times b\) tiles.
We give a uniform algorithm for deciding whether this area is
attainable. Its bit cost is singly exponential in a polynomial in
\(a\) and polynomial in the binary input length. In particular, the
dependence on the shorter side is effective. The construction
shortens one of the two tile orientations, identifies strip boundaries
after independent increases of their lengths, and then bounds the
lengths needed for a common packing. For a large vertical remainder
we use exchanges that move a group of tiles in both directions.
Our equality theorem concerns waste before rounding to an area
congruence. We also compute the optimum within the same time
bound when the smaller compacted pallet dimension is at distance
at least \(a^3\) from all multiples of \(b\). In the latter
range a polynomial in \(a\) bounds the number of grids in some optimum.
\end{abstract}
\maketitle

\section{The decision problem}

The input to binary pallet loading consists of a rectangular board,
two tile lengths and a requested number of tiles, all positive integers
in binary. One can use either axis-parallel orientation independently
and allow contact along the boundaries. The existence of polynomial
certificates for all inputs remains open \cite{TOPP,Marenco}. We
study two promises specified by the input integers.

After division by the greatest common divisor of the tile lengths,
round the two board lengths down. Write \(W\ge H\) and \(a<b\)
for the resulting board and tile lengths, and \(L\) for the original
input bit length. This normalization preserves the decision even with
real translations. After scaling, flooring the lower coordinates
preserves the wall inequalities and any true separating inequality
between two rectangles, since their sides are integral. Scaling back
proves the converse. We therefore work with integer coordinates and
unit cells. Equal tile sides reduce to \(1\times1\) and are immediate.
For a positive modulus \(m\), write \(\res{x}{m}\) for the least
nonnegative residue and put
\[
 D_m=\min\{rt,(m-r)(m-t)\},\qquad
 r=\res{W}{m},\quad t=\res{H}{m}.
\]
Both \(D_a\) and \(D_b\) bound the waste from below
\cite{Barnes}. A \emph{grid} is a rectangle filled by a rectangular
array of tiles of one orientation.

\begin{theorem}\label{main}
On the promise
\begin{equation}\label{eq:promise}
           WH-nab=D_b
\end{equation}
there is an algorithm with bit cost \(2^{\pp(a)}L^{O(1)}\) deciding
whether \(n\) tiles fit. Every positive answer has a packing in
\(2^{\pp(a)}\) grids, which the algorithm can output. One can also
test attainability of \(D_b\) without a count input.
\end{theorem}

\begin{theorem}\label{th:away}
Shorten each normalized board length to the greatest filling sum
not exceeding it, and let \(H_*\) be the smaller resulting length.
If the distance from \(H_*\) to every multiple of \(b\) is at
least \(a^3\), an optimum can be computed in
\(2^{\pp(a)}L^{O(1)}\) bit time and has a packing in \(\pp(a)\)
grids. This holds for every requested count.
\end{theorem}

A filling sum is a nonnegative integer combination of \(a\)
and \(b\). Such shortening preserves all achievable counts by the
longest-path coordinate changes in \cite[Section 1]{Basis}.
Fix one true separation per pair and use the resulting directed
graph on each axis, weighting each edge by the length of its
predecessor. The coordinates strictly increase along edges.
Replacing lower coordinates by longest incoming path lengths
preserves separation, and all upper endpoints become filling sums.
For our stated time bound one may try all residues of
the second coefficient modulo \(a\). For each representative
in \([0,a)\) use the largest first coefficient that fits, if any.

The running time is uniform in all dimensions. For each fixed shorter
side, a finite-basis argument gives a polynomial algorithm for every
count \cite{Basis}, without providing a computable bound on its list
of initial layouts as the shorter side varies. Here we obtain an
effective parameter bound in the equality case. The long side, the
two walls and the requested count can all be exponentially large in
the bit length. A grid list uses a lower corner, two multiplicities
and an orientation per entry. Containment, disjoint interiors of the
boxes, and the sum of the products of the multiplicities can be checked
in polynomial time in the input and list lengths, without enumerating
individual tiles. Thus the result gives polynomial-bit certificates
also for a slowly growing shorter side, for example
\(a=O(\log\log(L+4))\). Theorem~\ref{th:away} gives
polynomial-bit certificates even for \(a\) polynomial in \(L\)
under its distance hypothesis.

If one asks for attainability without a count, the area first gives
the only candidate, with a nonintegral or negative candidate
impossible and zero handled separately. The promise in
\eqref{eq:promise} need not imply \(D_b=D_a\), a hypothesis in one
of the array criteria of \cite{Uniform}. Conversely the theorem does
not assume that enough area after the bar tests suffices to pack.

\subsection{The two signs}
We dispose of the elementary cases first. If neither orientation
fits, reject every positive request. If only one fits, the ordinary grid gives the maximum. For the upper bound,
bin the lower coordinates independently by the oriented widths and
heights. Two tiles in the same pair of bins overlap. For \(a=1\) the bar
tilings described in \cite[Section 2]{Basis}
suffice. For \(a=2\) use \cite[Section 8]{Uniform}. For the
remaining cases take \(a\ge3\) and \(W,H\ge b\).
To test for a filling sum \(Z=\alpha a+\beta b\) take the least
possible nonnegative residue of \(\beta\) modulo \(a\). A perfect tiling requires a filling sum
on each axis and \(D_a=D_b=0\). These conditions suffice. If
the two divisibilities occur on different axes, use a single grid.
If both occur on one axis, it is divisible by \(ab\) and a filling
sum across it gives two grids. This also proves the rule used below
for adding complete strips of width a multiple of \(ab\).

For positive \(D_b\), test each sign \(s\in\{1,-1\}\) for which
\begin{equation}\label{eq:coordinates}
 W=Qb+sD,\qquad H=Sb+sF,\qquad 0<D,F<b,\qquad DF=D_b .
\end{equation}
Here \(Q,S,D,F\) are determined by the sign. A column residue
modulo \(b\) is called special if it occurs \(Q+s\) times,
and ordinary if it occurs \(Q\) times. Thus the special residues
are the first \(D\) for the positive sign, and the last \(D\)
for the negative sign. Similarly there are \(F\) special row
residues. A sample consists of all lines in one residue class.
A full sample has no vacant cell on any of its lines.

\begin{lemma}\label{lem:vacancy}
For \eqref{eq:promise} with positive waste, any packing has a
sign in \eqref{eq:coordinates} for which precisely the pairs of
special residues have one vacant cell each. All other pairs
have none.
\end{lemma}
\begin{proof}
For residues \(i,j\) let \(Q_i,S_j\) count the columns and rows
and \(w_{ij}\) count their vacant intersections. A tile of
width \(b\) uses one column of each residue and a tile of height
\(b\) uses one row of each residue. Thus
\(w_{ij}=Q_iS_j-u_i-v_j\) for some \(u_i,v_j\).
Group each axis by whether its sample size is the ceiling or the
floor. In the resulting four blocks, the sum of the minima
of the ceiling--ceiling and floor--floor blocks exceeds that of
the mixed blocks by one. Indeed one can choose the minimizing
indices separately in each class. One same-type block therefore
has all entries positive. This proves the lower bound \(D_b\),
and equality forces the stated form, including in a tie.
The same proof works modulo \(a\).
\end{proof}

\section{Shortening one orientation}\label{sec:shorten}

We allow horizontal tiles of width \(b\) and height \(a\),
and vertical tiles of width \(a\) and height \(c\). The width
of the board is still \(Qb+sD\) but the height is \(Y=Sc+sF\),
with \(F<c\). The row modulus is now \(c\). We will also use
\(c<a\). Special and ordinary classes on each axis are defined
using its own modulus. A packing with vacancies confined to pairs
of special residues has exactly one vacancy at each such pair,
by taking two differences of the intersection formula in
Lemma~\ref{lem:vacancy}.

The following variation allows excess waste. Suppose some ordinary
row sample is full. Subtract its row-sample entries in the table \(w_{ij}\)
from the others, with \(i\) indexing the first axis. Then
\begin{equation}\label{eq:extra}
 w_{ij}=\mathbf1_{i\ \mathrm{special}}\mathbf1_{j\ \mathrm{special}}
          +\mu_j,\qquad \mu_j\ge0.
\end{equation}
Indeed \(Q_i=Q+s\mathbf1_{i\ \mathrm{special}}\) and the change of
row count is \(s\mathbf1_{j\ \mathrm{special}}\). The addend
is the count for any ordinary \(i\). The waste is \(DF+bE\),
where \(E=\sum_j\mu_j\). It is enough to check one full ordinary
row sample and a total of \(E\) vacancies in one ordinary column
sample. In particular \(E=0\) is exactly the specified pattern
of Lemma~\ref{lem:vacancy} for this sign.

\begin{lemma}\label{lem:contract}
Start with \(c=b\), and require a full ordinary row sample and
waste \(DF+bE\). One may replace \(c\) by the least positive
integer congruent to \(b\) modulo \(a\) and greater than \(F+E\),
if this decreases \(c\). This preserves existence in both directions.
A grid list for the shorter problem lifts without increasing the
number of grids.
\end{lemma}
\begin{proof}
Consider a downward step from \(c\) to \(c-a>F+E\).
Select an ordinary full row sample. Move each integer endpoint \(y\)
to
\[
     y-a\,\#\{\text{selected rows strictly below }y\}.
\]
This formula on endpoints need not be monotone on all integers.
To verify it, look down a single column, subdivided into tiles and
vacant unit cells. Every vertical tile meets exactly one selected row
and loses \(a\) units of height. Every horizontal tile meets at most
one, and is either unchanged in height or deleted. A vacant unit cell
never meets a selected row. All lengths of the subdivision remain
nonnegative. Each surviving tile uses the same new endpoints in
every column in which it occurs. This proves separation and
containment. The height loses \(Sa\), and the waste is unchanged.

Each old row residue containing a vacancy maps to a single new
residue because shifting by \(c\) shifts its image by \(c-a\).
There were at most \(F+E\) such residues. The special interval
maps to the special interval, since the chosen residue is ordinary
and \(c-a>F\). The vacancies therefore occupy at most \(E\)
ordinary row residues. Some ordinary sample is still full and
the step can be repeated.

To expand, choose a full ordinary row sample in the smaller
problem and increase each selected unit row's height by
\(b-c\) in one operation. Each vertical tile gains this much
height. The height of each horizontal tile remains a positive
multiple of \(a\), so divide it into horizontal tiles. The space
added is filled and the full ordinary sample gives a full ordinary
sample after expansion. For a grid the same argument applies to the
whole box. At an endpoint the number of earlier selected rows is
a quotient with a remainder correction. This computes the lift
in polynomial bit time.
\end{proof}

\subsection{A simultaneous change on both axes}

For clarity we give the signed version of the geometric argument.
It applies to any partition into boxes, with the individual vacant
cells treated as additional boxes. For integer coordinate changes
\(f,g\), send
\[
 [x,x+w)\times[y,y+h)\quad\text{to}\quad
 [f(x),f(x+w))\times[g(y),g(y+h)).
\]
\begin{lemma}\label{lem:signed}
Assume \(f(0)=g(0)=0\), the two new wall lengths \(f(W),g(H)\)
are nonnegative and every box has nonnegative new width and height.
Then the images, after dropping empty boxes, partition the new board.
\end{lemma}
\begin{proof}
For a point \((u,v)\) put \(P(x)=\mathbf1_{u<f(x)}\) and
\(R(y)=\mathbf1_{v<g(y)}\). The image of a box has indicator
\[
             (P(x+w)-P(x))(R(y+h)-R(y)).
\]
Expand this as a sum of products of first differences over the unit
cells of the original box. The individual summands can be negative.
After summing over all boxes, telescope over the original board.
The result is exactly the indicator of the new board. The summands
indexed by whole boxes are nonnegative indicators, so this identity
proves containment as well as disjointness.
\end{proof}

\begin{theorem}\label{th:progress}
Let \(a,c,Q,S,D,F\) be positive integers, \(D+F<c\), and
\(s\in\{1,-1\}\). Write \(W=Qc+sD\), \(H=Sc+sF\).
Suppose that \(WH=nac+DF\) for an integer \(n\ge0\).
For any integer \(k\ge0\), the following are equivalent.
\begin{enumerate}
\item \(n\) tiles of size \(a\times c\) fit in \(W\times H\).
\item \(n+kQS\) tiles of size \(a\times(c+ka)\) fit in
\((W+kaQ)\times(H+kaS)\).
\end{enumerate}
One may lift a grid certificate in a single operation of polynomial
bit cost even when \(k\) is exponential. No ordering of \(a,c\)
or coprimality is required.
\end{theorem}
\begin{proof}
The displayed dimensions give the same waste \(DF\) throughout.
At each period \(d=c+ja\) the competing product
\((d-D)(d-F)\) is strictly larger. Lemma~\ref{lem:vacancy}
uses no ordering or coprimality and shows that every ordinary
sample is full in any packing with this waste.

Choose one ordinary sample on each axis. Lengthen each selected
column and row by \(ka\) to prove the forward direction directly.
Each tile becomes an aligned grid and the gaps are unchanged.
The same holds for a grid of tiles. The only endpoint computations
are counts of a single residue in an interval and multiplication
by \(ka\).

For the reverse step \(d\to d-a\), \(j\ge1\), subtract \(a\)
at every selected column and row, using the two endpoint formulas
of Lemma~\ref{lem:contract}. A length \(d\) becomes \(d-a\).
A length \(a<d\) meets at most one selected line and becomes
\(a\) or zero. Each vacant cell keeps its two unit lengths.
Apply Lemma~\ref{lem:signed}. All surviving tiles have the
required dimensions and all vacancies are accounted for.
Iteration proves the equivalence.
\end{proof}

For a strict positive product at \(b>a\) we can therefore
reduce \(b\) in one step to the least \(c>D+F\) in its
residue class modulo \(a\), with the two sample sizes fixed.
If \(c<a\) the roles of the tile sides can change. To reduce
again, recompute the conditions for the new longer side. Each
interchange follows one Euclidean division, since then
\(c=\res ba\). A step without interchange ends the procedure.
Hence the whole sequence of arithmetic equivalences takes
polynomial bit time. As an example, the square of side seven
packs four \(4\times3\) tiles around a unit vacancy. Thus the
optimum on a square of side \(7+8k\) for \(4\times(3+4k)\)
tiles is \(4+4k\), also the area floor.

\section{Pumping with two horizontal lengths}\label{sec:pump}

We give the effective bound underlying the small-\(F\) case.
The sign is prescribed and the two products need not be ordered.

\begin{theorem}\label{th:pump}
Let \(a<b\) be coprime, \(W,H\ge b\), and take the representation
in \eqref{eq:coordinates} without the restriction \(DF=D_b\).
For \(E\in\N\), the existence of an integral packing with
waste \(DF+bE\) and some full ordinary row sample is decidable in
\[
                2^{\pp(a+S+F+E)} L^{O(1)}
\]
bit operations. Here \(L\) includes the input \(E\). A packing
with that property can be returned in at most
\(2^{\pp(a+S+F+E)}\) grids.
\end{theorem}

In this theorem the extra condition concerns integer coordinates.
It comes for free in the application of Lemma~\ref{lem:vacancy}.
By Lemma~\ref{lem:contract} take \(c\le F+E+a\), so
\(Y=Sc+sF\) is polynomial in the parameter. Keep the witness
index of the full row sample fixed during the following argument.
In the horizontal period \([0,b)\) distinguish the two consecutive
parts, special and ordinary, of lengths \(D,C=b-D\), in the order
prescribed by the sign. Use the first ordinary column in each
period as the reference, so exactly \(E\) vacant cells in the
board lie on reference columns.

\subsection{Joining two cuts}

A horizontal length change is specified by replacing each unit
column in a period by a positive number congruent to one modulo
\(a\). Use the same changes in every period. This enlarges the
period to \(b'\), and \(D,C\) to \(D',C'\). Horizontal tiles now
have width \(b'\), and the width of each vertical tile remains a
multiple of \(a\). Split it into vertical tiles of width \(a\).
The required rows remain full. Each reference column is mapped
to a run whose first column is the new reference, with the same
vacancies there.

Use the cuts \(x=ib\), \(0\le i<Q\), including the left wall.
At each cut record the following data.
\begin{enumerate}
\item Record \(i\bmod a\), and the number of vacancies so far
on reference columns strictly to the left.
\item For each tile straddling the cut, record its orientation
and vertical interval. For a vertical tile record its remaining
width in \(\{1,\ldots,a-1\}\).
\item The right edges of straddling horizontal tiles have offsets
in \((0,b)\) from the cut. Record the weak order of these offsets
together with the part boundary and both ends of the period, and
their residues modulo \(a\). For any part declared fixed, record
also the exact positions within that part.
\end{enumerate}
If all fixed parts have size at most \(T\) (take \(T=0\) if
there are none), a convenient upper bound on the number of records is
\[
       N(T)=a(E+1)\big(10a^2(Y+3)^4(T+1)\big)^{Y+3}.
\]
Indeed at most \(Y\) tiles straddle the cut. In increasing vertical
order store their endpoints, a flag, one of at most \(Y+3\)
ranks, a residue or remaining width and, if used, a position.
Empty slots and the rank of the boundary fit the displayed bound.

\begin{lemma}\label{lem:pump}
Two equal records allow a decrease of \(Q\) by a positive multiple
of \(a\), possibly increasing the nonfixed horizontal parts by
multiples of \(a\). The full sample and reference count are preserved.
\end{lemma}
\begin{proof}
Let the cuts be \(ib,jb\), with \(i<j\). Keep the portion before
the first cut and the portion after the second cut. Use two copies
of the original board to enlarge these portions independently.
In each part, the positive distances between consecutive distinct
recorded offsets, including its two ends, are congruent modulo \(a\)
in the two copies. Increase each to the larger of the two, by
stretching one unit column in that distance. Fixed parts do not
change. The new periods and all recorded offsets agree exactly.

After subdivision, a straddling vertical tile leaves a unique
straddling tile with the same remaining width as before, since
both portions have unchanged residues modulo \(a\). A horizontal
tile straddles with the new matched offset, since its left edge
is one period before its right edge. Thus the two portions join
by matching the cut tiles. No other tile crosses the join. Moving
the later portion left by \((j-i)b'\) now gives \(Q'=Q-j+i\ge1\).
The ordinary sample of rows is still full, and the prefix counts
of reference vacancies agree. The total on reference columns
therefore remains \(E\).
\end{proof}

\subsection{A bound on the enlarged lengths}

We must bound the lengths after the joins in order to return to
the original problem. For each period mark the part endpoints and
the two ends of its reference column, and mark the offsets modulo
the period of all horizontal tile ends on the board. Transfer the
same marks to every copy. As each horizontal tile uses one column
in a specified residue, there are at most \((Q+1)Y\) of them.
There are at most \((Q+1)Y+4\) subintervals per period.

\begin{lemma}\label{lem:cap}
Given \(Q\le N\), any nonfixed part can be replaced by a positive
congruent length at most
\[
     B(N)=\big((N+1)Y+4\big)\,a(a+1)^Y
\]
without increasing it or changing the other part. If needed,
it can then be increased by any multiple of \(a\).
\end{lemma}
\begin{proof}
Between consecutive marks the set of rows occupied by horizontal
tiles is constant within each copy. The other rows use vertical
tiles or vacancies, subject to the full-row requirement. A vertical
tile occupies \(c\) successive rows for \(a\) columns. At each
unit cut store, for every row, the remaining width of any such
continuing tile, or zero. Consecutive equal positive entries are
grouped from the bottom into intervals of height \(c\), which
recovers the straddling tiles. The transitions consume a column,
decrease pending widths, and start any new vertical tiles in
available rows. There are at most \(M=(a+1)^Y\) states.

Keep the reference column unchanged. In any other positive
subinterval of length \(l\), a path of length \(l\) between
the prescribed states exists in each copy. There is a positive
such path of length at most \(aM\), congruent to \(l\) modulo
\(a\) and no longer than \(l\). Indeed take a shortest positive
path with the required residue by augmenting the state by time
modulo \(a\). This includes the case of a shortest nonempty
return. Further, any positive path can be lengthened by multiples
of \(a\) with the same end states. Repeat one column an additional
\(a\) times, dividing the elongated vertical tiles again at width
\(a\). This also works for tiles entering or leaving the interval,
because the prescribed unfinished widths at its ends are unchanged.

Use the largest of the short lengths for all copies of this
subinterval. Only copies actually on the board need be considered.
If there is none, take the least positive representative. No
partial copy is cut in its interior, since the wall remainder is
a part boundary. The subintervals now join with their old vertical
states, and their horizontal tiles still have width one new
period. The reference count and the full sample persist. The
number of subintervals gives the bound. The final increase is
the horizontal length change used above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pump}]
Set \(T_0=0\) and \(T_{i+1}=T_i+B(N(T_i))+a\) for \(i=0,1,2\).
One of the intervals \((T_i,T_{i+1}]\) contains neither of the two
original lengths \(D,C\). Declare lengths at most \(T_i\) fixed.
The others are greater than \(T_{i+1}\). Use Lemma~\ref{lem:pump}
repeatedly until \(Q'\le N(T_i)\), keeping \(Q'\equiv Q\bmod a\).
Lemma~\ref{lem:cap} then reduces the nonfixed parts to lengths
at most \(T_{i+1}\), hence below their original lengths.
There is no need to compute bounds larger than the input lengths.
One may replace \(N(T_i)\) by its minimum with \(Q\), and cap
\(T_{i+1}\) at \(\max(C,D)\). If this last cap is reached,
the next stage can hold both parts fixed. If the height has
no filling sum, reject immediately for \(Q>E\).
Even without clipping, all bounds have bit length polynomial in \(a+S+F+E\), since
there are just three iterations.

Enumerate \(1\le Q'\le\min(Q,N(T_i))\) and the bounded part
lengths just specified, retaining the residues modulo \(a\).
Require the original height \(H\) to have a filling sum when
\(Q'<Q\). If \(Q\le N(T_i)\) we can keep \(Q'=Q\), so
the requirement cannot obstruct completeness. When the reduction
of \(Q\) is needed, \(Q>N(T_i)>E\) and one of the original
\(Q\) reference columns is full. Try all ordinary row samples
as candidates for the required full one. For each small board
use a column scan as in Lemma~\ref{lem:cap}, now allowing both
kinds of tiles and keeping the orientation with each pending
width. Prohibit vacancies on the chosen rows. Count vacancies on
reference columns up to \(E\), rejecting a larger total and
requiring equality at the end. This tests precisely the stated
conditions by \eqref{eq:extra}. The scan starts and ends without
pending tiles. Each dimension, the number of states and the number
of choices for a new column are bounded by \(2^{\pp(a+S+F+E)}\),
since the height is polynomial and the other numbers have
polynomial bit length.

Conversely, enlarge the horizontal parts to their original lengths,
restore the tile height by Lemma~\ref{lem:contract}, then append a
completely filled strip of width \((Q-Q')b\). The strip needs
at most two grids, and adds a multiple of \(a\) whole periods.
These operations preserve a full ordinary row sample and give
the required waste by \eqref{eq:extra}. The finite scan may
store one predecessor per state and column. Each tile found
becomes just one grid under the length changes. A change in
a part can be concentrated at one unit column and evaluated at
any endpoint by division. Neither large dimension must be scanned.
\end{proof}

\section{Changing the phases of the bands}\label{sec:loop}

Assume \(a\ge3\) and \eqref{eq:coordinates}, with a filling sum
\begin{equation}\label{eq:sum}
 H=U+\beta b,\qquad U=mb+sF,\quad m=S-\beta,\quad a\mid U.
\end{equation}
We now construct packings when \(F\) is large. A band of height
a multiple of \(a\) uses horizontal tiles, and a vertical band of
height \(b\) uses vertical tiles. Its phase is the residue of its
starting coordinate modulo the tile width.

\begin{lemma}\label{lem:loop}
Let \(m,\beta\ge1\), \(Z=a+S+4\), \(Q>Z^{18}\),
\(F\ge Z^3\). Set \(\varepsilon=\res{\beta W+s mD}{a}\).
Take \(\varepsilon_1=\varepsilon\), all other
\(\varepsilon_j=0\), and \(r_j=\res{s(\varepsilon_j-W)}{a}\).
Here \(1\le j\le\beta\). A packing of waste \(DF+b\varepsilon\)
in \(\pp(Z)\) grids can
be found in polynomial time in \(Z,L\) in any of the following
cases.
\begin{enumerate}
\item \(mD\ge\sum_j r_j\).
\item \(s=1\).
\item \(s=-1\) and \(m\ge3\).
\end{enumerate}
\end{lemma}

\begin{proof}
We use the adjacent exchanges of \cite[Sections 15 and 21]{Uniform}
and \cite[Section 5]{Three}. A group of horizontal bands of
combined height \(u\) and common phase exchanges places with one
adjacent vertical band. The horizontal group ends at \(x\) and
resumes at \(x+\delta\). The vertical band ends at \(x+\delta\)
and resumes at \(x\). The condition is
\[
                    \delta(u-b)\ge0,
\]
and this quantity is exactly the waste. Indeed, advance both parts
in whole tiles to their specified ends. When \(\delta>0\), the old
and new vertical bands in the intervening strip occupy opposite
ends of its height \(u+b\), leaving \(u-b\) between. When
\(\delta<0\), the horizontal groups instead occupy opposite ends.
This argument in terms of the free regions to the right of the
starts also permits splitting horizontal groups along tile lines.

There is always a suitable \(x\) between the largest current
start plus \(b\) and that number plus \(ab\), for
\(|\delta|\le b\), by the Chinese remainder theorem. Zero shifts
let us choose any interleaving of the two lists of bands, keeping
their orders within each kind. In particular any consecutive
interval on the horizontal list with a common phase can meet any
one specified vertical band. One may take a common end for
several horizontal runs even if their starts differ by multiples
of \(b\).

Begin with a list of horizontal bands of total height \(U\) and
\(\beta\) vertical bands, all with phase zero. We will give every
horizontal row net displacement \(sD\). If the shifts experienced
by vertical band \(j\) use horizontal displacements summing to
\(sC_j\), that band resumes with phase \(-sC_j\). Thus the required
conditions on the signed integers \(C_j\) are
\[
   C_j\equiv r_j\pmod a,\qquad \sum_{j=1}^{\beta}C_j=mD .
\]
These allow us to finish every horizontal band at \(W\) and
vertical band \(j\) at \(W-\varepsilon_j\). Compatibility follows
from \((WH-DF)/b=\beta W+Q U+s mD\).
Write \(R_0=\sum_j r_j\), \(\rho=\res{-sb}{a}\), so
\(1\le\rho<a\) and \(F\equiv m\rho\pmod a\).

When \(mD\ge R_0\), choose \(C_j\) nonnegative by adding the
extra multiple of \(a\) to the first of the \(r_j\).
Split \(F\) into \(m\) positive numbers \(t_i\) by using \(\rho\)
for the first \(m-1\) and the remainder for the last. The groups of
heights \(b+s t_i\) have sum \(U\) and each is a positive multiple
of \(a\). Allocate \(D\) units from each group to the vertical
bands with these column sums \(C_j\). For example intersect the
two partitions of the integer interval of length \(mD\) into
the prescribed row and column lengths. For an entry \(d_{ij}\)
use a shift \(s d_{ij}\). Each group stays intact, and the interior loss
is \(\sum_{ij}d_{ij}t_i=DF\).

Now suppose \(mD<R_0\). Set \(J=R_0-mD\), a positive
multiple of \(a\). Use \(C_1=r_1-J\) and \(C_j=r_j\) for \(j>1\).
We will have \(R_0\) forward moves of shift \(s\) and \(J\)
return moves of shift \(-s\). Give \(r_j\) forward moves to
vertical band \(j\) and all the returns to the first band. The
horizontal list needs \(D\) passes, each advancing every row by
\(s\). The small numerical bound \(D<\beta a\) is essential here.

In a pass trace a prefix of the horizontal list from height \(0\)
to \(U\). On a forward move increase its length by \(b+s t\),
and on a return decrease it by \(b-s t\), with the following
values of \(t\). Normally use \(\rho\) for a forward move and
\(a-\rho\) for a return. Add whatever is needed on the last
forward move to make the sum of the \(t\)'s in the pass \(F\).
This increment is a nonnegative multiple of \(a\) since the
initial sum is at most \(m\rho+Ja\le Z^3\). In each move exchange
exactly the difference of the two prefixes. This is a consecutive
group of height a positive multiple of \(a\). The prefix has
advanced by \(s\) from its phase at the beginning of the pass,
and the suffix retains the original phase. These assertions are
preserved on both kinds of move. The cost of a move is \(t\).

Use \(m\) forward moves on every pass, with \(J\) extra
forward--return pairs on the first pass only. For the positive
sign put these pairs before the ordinary moves. For the negative
sign put them immediately after the first ordinary forward move.
Indeed the prefix length at each step is \(kb+sT\), where \(k\)
counts forward moves minus returns so far and \(T\) is the partial
sum of the \(t\)'s. In the positive case \(0\le k\le m\) keeps it
in \([0,U]\). In the negative case \(1\le k\le m-1\) between
the endpoints, since \(m\ge3\). Hence every move is possible.
The passes cost \(DF\). In either construction the terminal
gaps cost another \(b\varepsilon\).

For a width check there are at most \(3Z^3\) specified exchanges
in either construction. Cutting the horizontal list at all their
endpoints gives at most \(6Z^3+1\) pieces. Each desired interleaving
uses at most \((6Z^3+1+\beta)^2\) zero exchanges by sorting the
two lists. Each exchange increases the largest start by at most
\(ab+2b\). Their product, including the specified exchanges,
is less than \((Z^{18}-1)b\), so the terminal runs fit even after reserving \(\varepsilon< a\)
units of the width. Recording the runs as grids proves the claimed complexity.
\end{proof}

\begin{corollary}\label{cor:all}
With the hypotheses of Lemma~\ref{lem:loop}, including one of
its three conditions and \(DF=D_b\), the optimum for arbitrary
requested counts is \(\fl{(WH-DF)/(ab)}\). Its value takes
polynomial bit time to compute.
\end{corollary}
\begin{proof}
The area after subtracting \(DF\) is divisible by \(b\), and
the construction uses exactly the quotient rounded down.
The bar bound proves optimality. All tests and the quotient
use binary arithmetic. For the existence of a suitable \(\beta\)
in the second and third conditions one can take the least positive
coefficient in a filling sum.
\end{proof}

\section{The remaining tests for a large remainder}\label{sec:largeF}

Assume \(W,H\ge b\). We require the specific vacancy pattern in
Lemma~\ref{lem:vacancy} for the chosen sign. In particular all
ordinary columns and rows are full, so \(H\) must have a filling
sum. If possible choose the \emph{least positive} coefficient
\(\beta\) of \(b\) in a filling sum of \(H\). It is at most \(a\).
If no positive coefficient is possible, use \(\beta=0\).
Set \(m=S-\beta\).

\begin{lemma}\label{lem:limit}
Suppose \(H=U+\beta b\) is its only filling sum.
\begin{enumerate}
\item If \(\beta=0\), the positive sign and \(a\mid D\) are
necessary and sufficient.
\item If \(m=0\), necessarily \(s=1\) and \(a\mid W\).
\item If \(s=-1,\ m=1,2\) and \(a\ge3\), then
\(mD\ge\beta\res{W}{a}\).
\end{enumerate}
\end{lemma}
\begin{proof}
Write \(U=\alpha a\). Every ordinary column has exactly
\(\alpha\) horizontal tiles and \(\beta\) vertical ones.
On any one ordinary column sample, each
horizontal tile occurs once. If \(\beta=0\), every row needs \(Q\) horizontal tiles, so the
negative sign is impossible. On an ordinary full row the remaining
width \(D\) is a multiple of \(a\). Conversely tile \(Qb\times H\)
horizontally and add vertical tiles in \(D\times Sb\), leaving
the special product. If \(m=0\), the positive sign is necessary
since \(U\ge0\).

Let \(X,Y_v\) be the counts of horizontal and vertical tiles. One
ordinary sample of columns gives \(X=Q\alpha\), whence
\begin{equation}\label{eq:Yv}
           aY_v=\beta W+s mD .
\end{equation}
When \(m=0\), each column has at most \(S=\beta\) vertical tiles,
so equality holds on every column. On an ordinary row sample
the vertical tiles occupy every cell. This forces \(a\mid W\).

We show that for the negative sign with \(m=1,2\), again every
column has at most \(\beta\) vertical tiles. For \(m=1\) this is
the height limit. For \(m=2\) a column with
a vacancy must have one at a special row residue. This residue
selects \(S-1=\beta+1\) rows. Every vertical tile in the column
meets exactly one of those rows, and one place is vacant. Hence
the column has at most \(\beta\) vertical tiles. On a full
column the count is exactly \(\beta\) by uniqueness.

In the last two cases of the negative sign, take a smallest
class of columns modulo \(a\). Every vertical tile meets it
once, so \(Y_v\le\beta\fl{W/a}\). Apply \eqref{eq:Yv} to finish.
\end{proof}

\begin{theorem}\label{th:long}
Suppose \(a\ge3\), \(W,H\ge b\), \(Z=a+S+4\),
\(Q>2Z^{18}\), \(F\ge Z^3\), and \(ab\mid WH-DF\).
For the sign in \eqref{eq:coordinates}, the following tests decide
the existence of the specified vacancy pattern in polynomial
\emph{bit} time.
\begin{enumerate}
\item Reject if \(H\) has no filling sum. If \(\beta=0\), accept
exactly for \(s=1,\ a\mid D\).
\item If \(\beta=a\), accept.
\item For \(1\le\beta<a\), if \(m=0\) accept exactly when
\(a\mid W\). For \(s=-1,\ m=1,2\), accept exactly when
\(mD\ge\beta\res{W}{a}\). In all other cases accept.
\end{enumerate}
In positive cases a grid list can be produced in time polynomial
in \(Z,L\).
\end{theorem}
\begin{proof}
For \(1\le\beta<a\) with \(m\le2\), \(U<3b\le ab\),
so the filling sum is unique. For \(m=0\) with \(a\mid W\),
tile \(W\times\beta b\) vertically and \(Qb\times F\)
horizontally. Otherwise use Lemmas~\ref{lem:loop}
and~\ref{lem:limit}. When \(\beta=0\) apply the first part of
Lemma~\ref{lem:limit}.

For \(\beta=a\), \(H\) is divisible by \(a\). Shorten \(W\)
by fewer than \(a\) multiples of \(b\) to make it divisible by
\(a\) as well. This preserves the area congruence, the sign,
\(D,F\) and the required width in Lemma~\ref{lem:loop}.
The first case of that lemma now applies for \(m>0\), and the
direct construction works for \(m=0\). Restore the removed
width with horizontal tiles.

Each construction leaves the prescribed pattern. For the
exchanges, all defects lie in the special columns because
the common end of a horizontal group has residue equal to its
current phase, and the moves of a pass use only the unit interval
between successive phases. In the nonnegative allocation each
group moves monotonically from \(0\) to \(sD\). All intervals
of waste therefore project inside the \(D\) special residues.
The intersection formula and total waste \(DF\) give the
required pattern, as one ordinary column sample is full.
Restoring complete strips changes no vacancy residues. Finally,
the decisions use only arithmetic and modular inversion on
integers of polynomial bit length.
\end{proof}

\subsection{Nine grids below the upper count}

\begin{proposition}\label{prop:nine}
Suppose \(3\le a<b\) are coprime, and
\[
 W=Qb-D,\qquad H=(\beta+2)b-F,\qquad
 0<D,F<b,\quad D+F<b,\quad 2\le\beta<a .
\]
Set \(r=\res Wa,\ \rho=\res ba\). Suppose
\[
  2\rho\le F\equiv2\rho\pmod a,\qquad
  D\le r,\qquad \beta r=a+2D.
\]
Let \(i\) be the least positive integer with \(ib\equiv D\pmod a\).
If \(Q>i\), the optimum is \((WH-DF)/(ab)-1\), attained with at
most nine grids.
\end{proposition}
\begin{proof}
The filling sum \(H=(2b-F)+\beta b\) is unique since
\(2b-F<ab\) and \(\beta<a\). At waste \(DF\), the negative
sign is forced. By Lemma~\ref{lem:limit}, \(2D\ge\beta r\)
would be necessary, a contradiction.

For \(t=\rho,F-\rho\) respectively make one layer of height
\(u+b\), with \(u=b-t>0\) divisible by \(a\).
Write \(x=ib\). In coordinates relative to the bottom of each layer
use the following four boxes.
\[
\begin{array}{cc|cc|l}
 \text{left}&\text{bottom}&\text{width}&\text{height}&\text{tiles}\\ \hline
 0&0&x&u&\text{horizontal}\\
 0&u&x-D&b&\text{vertical}\\
 x-D&b&W-x+D&u&\text{horizontal}\\
 x&0&W-r+D-x&b&\text{vertical}
\end{array}
\]
The last width is \((Q-i)b-r>0\), divisible by \(a\).
All other lengths also fit their orientations by construction.
The two gaps have areas \(Dt\) and \((r-D)b\). Stack the two
layers and add a vertical grid of width \(W-r\) and height
\((\beta-2)b\), omitted if empty. The total waste is
\(DF+b(\beta r-2D)=DF+ab\), proving integrality of the proposed
count and its optimality.
\end{proof}

\begin{example}\label{ex:nine}
Take \(a=4,\ b=11,\ W=54,\ H=49\).
Here \(\beta=3,\ D=1,\ F=6,\ r=2,\ i=3\).
The count 60 passes the area and bar tests. A column containing
a vacancy would have a vacancy at a residue occurring four
times, so could contain at most three vertical tiles. A full
column also contains three. The smallest class of columns
modulo four therefore allows at most \(13\cdot3=39\) vertical
tiles, whereas \eqref{eq:Yv} requires 40. Figure~\ref{fig:grid}
packs 59.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.151cm,y=.151cm]
 \foreach \x/\y/\w/\h/\n/\m in
 {0/0/11/4/3/2,0/8/4/11/8/1,32/11/11/4/2/2,33/0/4/11/5/1,
  0/19/11/4/3/2,0/27/4/11/8/1,32/30/11/4/2/2,33/19/4/11/5/1,
  0/38/4/11/13/1}{
   \ifnum\w=4\def\shadeval{34}\else\def\shadeval{11}\fi
   \foreach \i in {1,...,\n}{
    \foreach \j in {1,...,\m}{
       \draw[line width=.25pt,fill=black!\shadeval]
         ({\x+(\i-1)*\w},{\y+(\j-1)*\h}) rectangle ++(\w,\h);
    }
   }
 }
 \draw[line width=.65pt] (0,0) rectangle (54,49);
 \draw[line width=.65pt] (0,19)--(54,19) (0,38)--(54,38);
 \node[right] at (55,9.5) {\(23\)};
 \node[right] at (55,28.5) {\(23\)};
 \node[right] at (55,43.5) {\(13\)};
\end{tikzpicture}
\caption{Two layers of height 19 and a terminal grid. The numbers
on the right count the tiles in each part. The two interior gaps
have size \(1\times3\). The gaps on the right have total area 44.}
\label{fig:grid}
\end{figure}

A second instance, with \(b=1027,\ H=4617\) and
\(W=4108p+5134\), has optimum \(4617p+5769\) for every \(p\ge0\).
Here \(F=518\) and the two layers use horizontal groups of
heights 1024 and 512.

\section{Uniform bounds and examples}\label{sec:uniform}

\begin{proof}[Proof of Theorem~\ref{main}]
We use two previous estimates to restrict the width and height
parameters. For
\[
                    q=1+\fl{W/b}+\fl{H/b}
\]
an optimum has at most \(200q^3(q+1)^2(6+2q^2)\) grids
\cite[Section 6]{Uniform}. For a specified cap \(k\), the best
packing within that cap can be computed in
\((2ak)^{O(k)}L^{O(1)}\) bit operations \cite[Theorem 4.1]{Basis}.
In particular whenever \(q\) is polynomially bounded in \(a\)
we can solve the problem with the required bounds.

Put \(C_0=10^{10}\), \(M_0=4C_0 a^2\).
If both lengths are at least \(M_0 b\), shorten each by multiples of
\(ab\) into \([M_0 b,(M_0+a)b)\). Both boards meet the conditions
\(\min(W,H)\ge C_0ab\) and \(WH\ge5C_0^2a(ab)^2\).
The optimum waste on each is the least integer congruent to its
area modulo \(ab\) and at least \(\max(D_a,D_b)\)
\cite[Theorem 1.1]{Uniform}. The residues and hence those optima
in waste agree. Each shortened length has a filling sum, since
all lengths at least \(ab\) have one. Thus after solving the
bounded problem we may restore the strips in four grids.

Otherwise \(S\le M_0\) for either sign in
\eqref{eq:coordinates}. If \(Q\le2(a+S+4)^{18}\), the
bounded-\(q\) algorithm applies. It solves the original board
without having to prescribe the sign. In the remaining cases,
try the available signs. If \(F\ge(a+S+4)^3\), use
Theorem~\ref{th:long}. Otherwise use Theorem~\ref{th:pump} with
\(E=0\). A success gives a packing, and Lemma~\ref{lem:vacancy}
ensures that some sign succeeds whenever a packing exists.
The arguments on the normalized board and the scaling and grid
checks of Section 1 complete the proof.
\end{proof}

\begin{example}\label{ex:loops}
For any odd \(a\ge7\), take
\[
 b=16a^3-1,\quad F=8a^3+1,\quad H=3b+F,\quad W=Qb+1,\qquad
 Q\equiv(a+3)/2\pmod a .
\]
Take \(Q>2(a+7)^{18}\). The positive sign has \(m=1,\ \beta=2\)
and \(D=1\). Indeed \(a\mid b+F\), and \(W\equiv-(a+1)/2\pmod a\).
The ordinary nonnegative allocation needs at least \(a+1\) units
from a total of one. The first pass uses \(a\) forward--return
pairs and one final forward move. It realizes waste \(F\).
\end{example}

\begin{example}\label{ex:no}
For \(a\ge10,\ a\equiv1\pmod3\), let
\[
 b=16a^3+1,\quad F=8a^3+2,\quad H=5b-F,\quad W=Qb-1,\qquad
 Q\equiv1+(a+2)/3\pmod a .
\]
Take \(Q\ge6\). The negative sign has \(m=2,\ \beta=3,\ D=1\).
The proposed count \((WH-F)/(ab)\) is integral since \(a\mid 2b-F\)
and \(3W\equiv2\pmod a\). The other product is strictly larger.
Yet \(2<3\res W a=a+2\), so Lemma~\ref{lem:limit} rules it out.
Both tile sides and both board dimensions may grow exponentially
in the input length in these two examples.
\end{example}

\section{All counts away from multiples of the long side}
\label{sec:all}

We now work on compacted boards and denote their lengths by
\(W\ge H\). Write \(b=da+\lambda\), \(0<\lambda<a\).

\begin{lemma}\label{lem:closed}
Let \(3\le a<b\) be coprime, \(W=Qb-D\), \(0\le D<b\),
\(H=U+\beta b\), \(U=\alpha a\), \(1\le\beta\le a\).
For \(D>0\) assume \(U=2b-F\), \(2\lambda\le F<b\),
and put \(K_0=DF\). For \(D=0\) put \(K_0=0\).
In both cases assume
\[
         \alpha\ge d+a\beta,\quad d\ge a\beta,\qquad
         Q>(a+\beta+8)^{18}.
\]
Put \(r=\res Wa\). For \(1\le e\le a\) with
\(e\equiv\beta r-2D\pmod a\), a packing of waste \(K_0+be\)
exists in \(\pp(a)\) grids. The applicability test and count
take polynomial bit time.
\end{lemma}
\begin{proof}
Use the closed sequence of \cite[Section 21]{Uniform} without
assuming the two slope conditions on the column counts. Put
\(v=a\beta\). Index the horizontal rows from zero, in units of
\(a\). For \(i=0,\ldots,v-1\) give the interval
\([i,i+d+1)\) displacement \(+e\), and, except at the last
step, give its last \(d\) rows displacement \(-e\).
The next interval thus starts in a single phase. After the last
step, the first \(d+v\) rows all have displacement \(e\).
Return them by \(-e\) in two groups of lengths \(v,d\).
All moves are feasible by the adjacent exchange rule,
as \(ad<b<a(d+1)\) and \(v\le d\).
The net horizontal motion on each row is zero, but the sum of the
signed displacements of the groups is \(-e\).
Summing the exchange costs \(\delta(u-b)\) therefore gives waste
\(be\).

For \(D>0\), move each of the groups of \(d,\alpha-d\) rows
by \(-D\). Indeed \(0<\alpha-d\le d\) by the bounds on \(F\)
and \(\alpha\). This costs \(D(2b-\alpha a)=DF\), and gives
every horizontal row its required phase. In either case the
total group displacement is now \(-e-2D\), with positive
displacements summing to \(ve\).

Each move can be split, preserving its sign, among several vertical
bands. Specify the net displacement allocated to band \(j\) as
\(aC_j-r\), so its phase becomes \(r\). We require
\[
                \sum C_j=C=(\beta r-e-2D)/a<\beta .
\]
For positive \(C\), use \(C\) ones and the rest zero. Otherwise
give \(C\) to the first band and zero to the others. The positive
parts of the prescribed displacements sum to at most
\(\beta a\le ve\). Their negative parts therefore fit as well,
by the equation for the total. Assign surplus quantities of each
sign to the first band in a cancelling pair and split the moves
according to these totals. This preserves all final phases and costs.
One may also shorten the closed sequence by using
\[
      v=\max\{1,\lceil\max(0,C)(a-r)/e\rceil\}
\]
in place of \(a\beta\). This is the smallest positive length
providing the required positive displacement.

The moves use at most \(2v+3\) groups before splitting.
With the two signs allocated by intersection of consecutive
intervals, the number of exchanges after splitting is at most
\(2v+3+2\beta\). To position the groups and bands use the zero
exchanges in Lemma~\ref{lem:loop}. The same width estimate
applies with \(Z=a+\beta+8\), since there are fewer than
\(3Z^3\) specified exchanges. Horizontal groups not used in a
move may be arbitrarily tall. They need only a single grid for
each straight run. All terminal bands can finish exactly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:away}]
As before, dispose of single orientations and \(a\le2\).
The reduction to bounded \(S\) in Section~\ref{sec:uniform}
applies to the optimum without any promise on waste.
We may therefore assume \(\lceil H/b\rceil\le 4C_0a^2\)
and \(\fl{W/b}>2(a+\lceil H/b\rceil+8)^{18}\).
The complementary cases already have polynomial grid bounds
in \(a\). Write \(H=hb+t\). We have
\[
                   t,\ b-t\ge a^3 .
\]
Take the least positive coefficient \(\beta\) of \(b\)
in a filling sum of \(H\) if there is one, and zero otherwise.
Write \(U=H-\beta b\).

Suppose first \(H<ab\) and either \(\beta=0\) or \(U<b\).
Here Theorem 13.1 of \cite{Uniform} supplies a polynomial
grid bound. It gives a width threshold \(P(a)b\) for the period
\(ab\), with \(P\) an explicit polynomial. In particular, the
parameter \(E\) in that expression for \(P\) is \(16a^2\).
Together with the grid cap algorithm quoted in
Section~\ref{sec:uniform}, this gives the stated bit complexity.
In all other cases \(\beta>0\), since \(H\ge ab\) ensures
a positive coefficient. If \(U<b\) then \(H\ge ab\) and
\(\beta=a\).

If \(b\mid W\), the case \(U<b\) gives a perfect grid since
\(a\mid H\). For \(U\ge b\), apply Lemma~\ref{lem:closed} with
\(D=0\). Its size conditions follow from \(b\ge2a^3\) and
\(U\ge b+t\). The area divided by \(b\) has residue
\(\beta r\) modulo \(a\). When this residue is nonzero we
achieve the area floor. Otherwise test perfect tiling as in
Section 1. If that test fails, \(e=a\) gives one below the
area floor, which is then optimal.

Now suppose \(b\nmid W\). Choose a minimizing sign in
\eqref{eq:coordinates}, preferring the positive one in a tie.
When \(\beta=a\), reduce \(W\) by fewer than \(a\) multiples
of \(b\) to make it divisible by \(a\), as in
Theorem~\ref{th:long}. This preserves the residue
\(\varepsilon\) of \((WH-DF)/b\) modulo \(a\), since \(a\mid H\).
For \(m=0\) use the direct construction there. For \(m\ge1\)
the first case of Lemma~\ref{lem:loop} applies, since
\(R_0=\res{mD}a\le mD\), subject to the height check below.
Restore the completely tiled strip to attain the upper count.

To justify the height check also for general \(\beta\), if
\(m>a+2\) reduce \(m\) by multiples of \(a\) into
\([3,a+2]\). This shortens the height by multiples of \(ab\).
The width has a filling sum and the strips can be restored.
The value of \(\varepsilon\) is unchanged. For \(1\le m\le a+2\)
the proof of Lemma~\ref{lem:loop} works already for \(F\ge a^3\).
Indeed \(m\rho<a^3\), and if \(J>0\) then
\[
   m\rho+Ja\le m(a-1)+\big(\beta(a-1)-m\big)a < a^3 .
\]
This is the only use of the larger lower bound for \(F\)
in that proof.

It remains to treat \(\beta<a\), with \(U\ge b\).
The positive sign gives \(m\ge1\), and the negative sign gives
\(m\ge2\). Thus Lemma~\ref{lem:loop} attains the upper count
except possibly when \(s=-1,\ m=2\). In this last case,
\(U=b+t\) and \(F=b-t\). All conditions of
Lemma~\ref{lem:closed} hold, including
\(\alpha-d=(t+\lambda)/a\ge a^2\).
If \(\varepsilon>0\), take \(e=\varepsilon\) for the upper
count. For \(\varepsilon=0\) and \(2D\ge\beta r\), \(r=\res Wa\),
use the first allocation in Lemma~\ref{lem:loop} again.
Otherwise the strict minimum and Lemma~\ref{lem:limit} exclude
the upper count, and \(e=a\) attains exactly one fewer.
The height sum in this last exclusion is unique as \(U<2b\)
and \(\beta<a\). This proves the theorem.
\end{proof}

In the long-width case of this proof, outside the application
of Theorem 13.1 of \cite{Uniform}, the value alone takes
polynomial bit time even if \(a\) is exponential in \(L\).
Indeed the minimum positive coefficient in a filling sum is
obtained by modular inversion and comparison. The period counts, sign,
obstruction tests and final divisions use integers of \(O(L)\)
bits. No exchanges need be generated to verify that value.

For completeness, to compact a wall of length \(z\) in polynomial
bit time, subtract the least \(\res{z-ia}b\) for
\(0\le i<N=1+\fl{z/a}\). Binary search for this minimum.
The number of residues at most \(u\) is
\[
 T(N,b,-a,z)-T(N,b,-a,z-u-1),\qquad
 T(N,m,r,t)=\sum_{i=0}^{N-1}\fl{(ir+t)/m}.
\]
Reduce \(r,t\) modulo \(m\), summing the quotient terms directly.
Return zero for the reduced sum if \(r=0\) or \(N=0\).
Otherwise, counting the indices with \(ir+t\ge jm\) for
\(1\le j\le k=\fl{((N-1)r+t)/m}\) gives
\[
              T(N,m,r,t)=kN-T(k,r,m,m-t+r-1).
\]
The moduli follow the Euclidean algorithm, \(k\le N\), and
the intermediate integers have \(O(L)\) bits.

\section{Verification and scope}
The accompanying implementation distinguishes three operations.
One tests the signed band conditions and reductions by arithmetic
on the binary input. A second checks an explicit list of grids or
a smaller packing under Theorem~\ref{th:pump}. It counts marked
lines through each box by division, applies the length changes to
the endpoints, and checks the resulting boxes on the original
input. The third operation searches for a witness. Its worst-case
bounds are large. The programs provide limits for demonstrations
and signal an incomplete search when a limit is reached.

The finite checks include 1128 instances of
Proposition~\ref{prop:nine}, comparisons of the mixed scan to a
separate cell search, and original-input checks in both axis orders.
The tests also use a prefix walk with more than \(2^{1300}\) shifts
and a mixed certificate with more than \(2^{900}\) tiles in a
single block. These two checks do not generate the shifts or the
tiles.

The Lean 4 proofs with Mathlib include the signed coordinate argument
for tiles with unit vacancies, the progression equivalence with
real coordinates, the vacancy bound used for \(m=2\) and the
nine-grid optimum with explicit arithmetic cut and height parameters.
The checks include both infinite families with \(b=1027\) and
with square side \(7+8k\). The written proofs cover the
finite-state construction, the general walks, their scheduling bounds
and the running time. The implementations have been tested separately.
These arguments and programs are outside the Lean formalization.
The two main theorems leave open the dependence on the short
side for arbitrary requests. In particular,
a vacancy table with positive additional terms on both axes may lack
any full sample.

\end{document}